\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[letterpaper,hmargin=1.05in,vmargin=.95in]{geometry}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,format=hang]{caption}
\pdftrailerid{}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Low-energy spectral gaps in exactly stealthy slab media},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}\newcommand{\E}{\mathbb E}
\newcommand{\ii}{\mathrm i}\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\sinc}{sinc}
\newcommand{\one}{\mathbf 1}
\title{Low-energy spectral gaps in exactly stealthy slab media}
\author{Mark Gladden -- Astra 6.2\\[3pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Does a hole in a material's spatial Fourier spectrum force a transparent band at low energy? We construct one-dimensional layouts of identical slabs for which it does not. Every layout in a small coefficient ball in an explicit family has the same exact Fourier hole. For a dense countable intersection of open sets of parameters, the layout is nonperiodic and, with its geometry held fixed, admits intervals of uniform exponential evanescence at energies tending to zero. The contrast varies between intervals and can tend to zero faster than the energy. The mechanism is a second-order splitting of a folded resonance: an ordinary Fourier coefficient vanishes, but a rank-weighted sum over the same slab centers need not. The gap persists when slab edges move. A finite-cell enclosure also shows that this second-order mechanism can vanish at seven consecutive harmonics. In a separate stationary model, a filtered squared discrepancy has strictly positive variance inside the ordinary Fourier hole. We do not infer localization of eigenstates or accumulation of gaps at one prescribed contrast.
\end{abstract}

\section{A geometric hole and a wave gap}
A period-one array of four identical slabs at the positions $0,1/3,1/2,2/3$ has a simple property. Its density has no Fourier components strictly between zero and one cycle per unit length. Put the same array on a much larger period cell of length $L$. The two free waves of momenta $\pm\pi/L$ then have the same antiperiodic energy, but the Fourier coefficient that would couple them vanishes. With the original array there is no gap at this folded crossing for small contrast: it is an interior point of the first period-one band. We will displace the centers without filling the low-frequency hole. In the displaced material the direct coupling is still zero, but an indirect coupling can split the crossing. It can do so at successively longer scales in \emph{one} nonperiodic material.

For ordered centers $P$ and a common width $a$ below the minimum separation put
\[
 I_P(x)=\sum_{y\in P}\one_{[y-a/2,y+a/2]}(x),\qquad
 V_P=I_P-\rho a,\qquad H_{\lambda,P}=-\partial_x^2+\lambda V_P ,
\]
where $\rho$ is the center density. Endpoints can be assigned either value. The operator on $L^2(\R)$ has domain $H^2(\R)$. A \emph{geometric hole} means that the Fourier transform of the centered material vanishes on an open frequency interval about the origin. A \emph{wave gap} is an interval of energies in the resolvent set of $H_{\lambda,P}$. The notions concern different operators. We use cycle frequency, $\widehat f(\xi)=\int_{\R}f(x)e^{-2\pi\ii \xi x}\dd x$, for geometry and angular momentum $q=2\pi\xi$ for waves.

Let $L_j=3^{j+1}$ and $\nu_j=(L_j+1)/(2L_j)$ for $j\ge1$. For real $c\in\ell^1(\mathbb N)$ define
\begin{equation}\label{eq:model}
 S(x)=\sin(4\pi x)+\sin(2\pi x),\qquad
 F_c(x)=S(x)+\sum_{j\ge1}c_j\cos(2\pi\nu_jx),\qquad P_c=\{F_c=0\}\cap\R.
\end{equation}
The integer periods are nested. The weak modulation need not be periodic. We vary the geometry with $c$ only when selecting a member of the family. Varying the contrast $\lambda$ never changes that member.

\begin{theorem}[Constrained gap accumulation]\label{th:main}
There exist $\delta>0$ and $a_0>0$ such that the following holds for each fixed $0<a<a_0$. All $c$ in the open ball $\mathcal B=\{\|c\|_1<\delta\}$ give uniformly separated, relatively dense sets $P_c$ of density four, with the distributional identity
\begin{equation}\label{eq:hole}
 \widehat{\delta_{P_c}}=4\delta_0\quad\text{on }(-1,1).
\end{equation}
There is a dense $G_\delta$ subset $\mathcal R_a$ of this ball such that for every $c\in\mathcal R_a$ the material is nonperiodic. For every integer $n\ge1$ there exist $0<\lambda_n<1/n$ and a nonempty open interval $J_n\Subset(0,n^{-2})$ such that $\lambda_n/E<1/n$ on $J_n$. For this same $c$, on $\overline{J_n}$ the wave system at contrast $\lambda_n$ has an exponential dichotomy with constants uniform in energy and over the entire translation hull. In particular
\[
 J_n\cap\sigma(H_{\lambda_n,P})=\varnothing,\qquad
 \inf_{E\in J_n}\gamma_P(\sqrt E,\lambda_n)>0
\]
for each hull member $P$. Here $\gamma_P$ is the limit per unit length of the logarithm of the transfer matrix norm. The hull carries a uniquely ergodic translation law generated by the material.
\end{theorem}

Thus no common interval $(0,k_*)$ of almost-everywhere zero Lyapunov exponent can work at \emph{all} sufficiently small contrasts for these layouts. Indeed $\sqrt{J_n}$ has positive length, so removing a null set of wave numbers cannot restore such a band. The offending intervals can be very narrow. The conclusion neither requires nor provides a gap sequence at one prescribed nonzero contrast. Category in the particular ball $\mathcal B$ is not probability in an ensemble of arbitrary stealthy materials.

The point-pattern identity is inherited; the wave gaps require another argument. Bj\"orklund constructs nonperiodic stealthy point processes from the real zeros of band-limited perturbations of $S$ \cite[\S5]{bj}. That construction supplies the geometric setting and also a nonperiodic stationary example used in Section~\ref{sec:random}. Generic spectral gap opening for \emph{unconstrained} continuous limit-periodic potentials is well established. Damanik, Fillman and Luki\'c prove generic zero-measure Cantor spectrum, simultaneously at positive couplings \cite{dfl}. A residual set in a larger space need not meet the subfamily \eqref{eq:model}. In particular the slab heights and widths cannot be adjusted independently to open a gap here. We instead exhibit a nonvanishing quadratic coupling on every finite-period parameter slice and control its persistence when perturbations move discontinuities.

Fourth-order transport with missing lower-order scattering terms is also established, including non-Gaussian perturbations \cite{tess}. Recent work on stealthy discrete disorder treats quadratic splitting of degenerate levels \cite[App.~V.3]{vanoni}. For continuum point scatterers Yuan, Vanoni and Torquato express higher-order transmission terms using positional correlations \cite{yuan}. Effective-wave calculations predict a low-frequency transparency band \cite{kim}. Klatt, Steinhardt and Torquato found no evidence of localization in their simulated disordered stealthy samples of up to $10^4$ slabs \cite{klatt}. Our constrained limit-periodic geometries are not samples from that ensemble, and their narrow resolvent gaps do not contradict those observations. We do not infer an infinite-volume transport law from a single term of such an expansion. The mechanism below is the opening of a coherent gap, not a prediction of stochastic localization from four-point statistics.

The proof begins with the exact low-frequency identity. Section~\ref{sec:couple} identifies the missing resonant coupling as a Fourier coefficient of a squared primitive. Section~\ref{sec:witness} constructs a modulation whose squared primitive has the required harmonic on each period slice. Density and stability then prove Theorem~\ref{th:main}. The final sections compare an exact finite-scattering identity, a finite cancellation certificate and an infinite stationary fluctuation with the wave-gap result.

\section{The geometry on periodic slices and in the limit}\label{sec:geometry}
The identity $S(x)=2\sin(3\pi x)\cos(\pi x)$ gives the four zeros $b=(0,1/3,1/2,2/3)$ modulo one. At these points the slopes in order are $6\pi,-3\pi,2\pi,-3\pi$. Fix $r<1/24$ small enough that $|S'|$ is bounded away from zero on the closed $r$-neighborhoods of the zeros. The modulating sum in \eqref{eq:model} and its derivative are uniformly bounded by $\|c\|_1$ and $2\pi(5/9)\|c\|_1$. Choose $\delta$ so that monotonicity and the opposite endpoint signs persist on every neighborhood and $F_c$ has no real zero elsewhere. The zero $X_{m,l}(c)$ near $m+b_l$ is then unique. There is a single constant $C$ with
\begin{equation}\label{eq:move}
 |X_{m,l}(c)-(m+b_l)|<r,\qquad
 \sup_{m,l}|X_{m,l}(c)-X_{m,l}(d)|\le C\|c-d\|_1 .
\end{equation}
The mean value theorem gives the second estimate. Consecutive spacings lie between $1/6-2r$ and $1/3+2r$. There are $4T+O(1)$ points in every interval of length $T$, uniformly in the location and in $c$. We may take $a_0=1/6-2r$.

\begin{lemma}\label{lem:geom}
Equation \eqref{eq:hole} holds throughout $\mathcal B$. The same hole holds for $V_{P_c}$ including its zero mean.
\end{lemma}
\begin{proof}
The general zero-set Fourier identity and separation estimates are due to Bj\"orklund \cite[Props.~5.3, 5.6]{bj}. For clarity, a finite polynomial argument suffices on the periodic slices we need. If $c$ is supported on indices up to $j$, put $L=L_j$. Every frequency in \eqref{eq:model} is an integer multiple of $1/L$. With $z=e^{2\pi\ii x/L}$ the expression $z^{2L} F_c(x)$ is a degree-$4L$ polynomial with nonzero constant and leading terms. Its next possible power below $4L$ is $3L$: the other perturbing frequencies are strictly less than one. The $4L$ simple real zeros in one period give $4L$ distinct roots $z_p$ on the unit circle, exhausting the polynomial. Newton's identities for the normalized monic polynomial imply $\sum_p z_p^m=0$ for $1\le m<L$. Conjugation gives negative powers as well. Thus its periodic comb has zero Fourier weights at all nonzero multiples of $1/L$ of modulus less than one, and the constant weight is four.

Truncate an arbitrary $c$ after $j$ coordinates. By \eqref{eq:move} the indexed zeros converge uniformly. If $f$ is Schwartz, the sum of $\sup_{|h|<r}|f(m+b_l+h)|$ is finite, so the combs converge as tempered distributions. Applying the periodic identity to tests whose Fourier transforms are compactly supported in $(-1,1)$ gives \eqref{eq:hole}. Convolution with $\one_{[-a/2,a/2]}$ multiplies the transform by $a\sinc(\pi a\xi)$, where $\sinc t=\sin(t)/t$, completed by continuity at zero. Subtracting $4a$ gives the assertion for $V_{P_c}$.
\end{proof}

\section{The hidden periodic coupling}\label{sec:couple}
Write $f_q=L^{-1}\int_0^L f(x)e^{-\ii qx}\dd x$ at angular reciprocal frequencies $q\in(2\pi/L)\Z$. For a real bounded $L$-periodic potential $V$ with $V_0=0$, let $U$ be a periodic primitive, $U'=V$. If $q$ is a nonzero reciprocal frequency with $V_q=0$, then $U_q=0$ and $(U^2)_q$ is independent of the primitive constant.

\begin{proposition}[Folded resonance]\label{prop:gap}
Set $k=\pi/L$. Suppose $V_{2k}=0$ and $Q=(U^2)_{2k}\ne0$. The lowest pair of antiperiodic eigenvalues of $-\partial_x^2+\lambda V$ have the expansions
\[
 E_\pm=k^2+\lambda^2 d\pm\lambda^2|Q|+O_{L,V}(|\lambda|^3),\qquad
 d=\sum_{p\ne0,-2k}\frac{|V_p|^2}{k^2-(k+p)^2}.
\]
For every sufficiently small real $\lambda\ne0$ the open interval between the two eigenvalues is a positive-energy gap in the whole-line spectrum.
\end{proposition}
\begin{proof}
The free double eigenvalue has modes $e^{\pm\ii kx}/\sqrt L$; the orthogonal complement starts at $9k^2$. Denote the complementary projection by $\Pi^\perp$ and the projection onto the double eigenspace by $\Pi$. Ordinary projected resolvent perturbation \cite{dm} gives on the double eigenspace
\[
 k^2\Pi+\lambda^2 \Pi V \Pi^\perp(k^2-H_0|_{\Pi^\perp})^{-1}\Pi^\perp V\Pi+O_{L,V}(|\lambda|^3).
\]
Indeed $\Pi V\Pi=0$, and for $|\lambda|\|V\|_\infty$ small compared with $8k^2$ the eliminated resolvent has a norm-convergent Neumann expansion. The eigenvalue shift is $O(\lambda^2)$, so substituting $k^2$ in the second-order coefficient is valid. Reality gives equal diagonal entries. For the off-diagonal entry, write $k-p$ for the intermediate momentum. Its denominator is $p(2k-p)$, hence the entry is
\[
 \sum_{p\ne0,2k}\frac{V_pV_{2k-p}}{p(2k-p)}
 =-\sum_p U_pU_{2k-p}=-Q .
\]
The omitted terms on the right vanish since $U_{2k}=0$. The convolution converges absolutely by Cauchy--Schwarz. Diagonalizing the two-dimensional matrix gives the asserted splitting. Periodic Sturm--Liouville band ordering identifies the first and second antiperiodic eigenvalues as consecutive upper and lower edges of neighboring bands. Their strictly positive difference is therefore a gap, not merely separation of two eigenvalues on a finite sample. Nothing here bounds the remainder uniformly in the period.
\end{proof}

The coefficient can be computed directly from the centers. Let $0\le X_0<\cdots<X_{N-1}<L$, $\rho=N/L$ and $D'=\sum_j\delta_{X_j}-\rho$ on the circle. Thus $D$ is affine of slope $-\rho$ between unit jumps. Put $w_j=j-\rho X_j$ and
\[
 A(q)=\sum_j e^{-\ii qX_j},\qquad B(q)=\sum_j w_j e^{-\ii qX_j}.
\]
\begin{lemma}[Rank and decoration]\label{lem:rank}
Let $a$ be smaller than the minimum circular spacing. If $q\in(2\pi/L)\Z\setminus\{0\}$ and $A(q)=0$, then
\[
 (D^2)_q=\frac{2B(q)}{\ii q L},\qquad
 (U_a^2)_q=a^2\sinc(qa/2)(D^2)_q ,
\]
where $V_a=U_a'=I_P-\rho a$. Moreover
\[
 |B(q)|^2=-\frac12\sum_{i,j}(w_i-w_j)^2\cos(q(X_i-X_j)).
\]
\end{lemma}
\begin{proof}
The midpoint value of $D$ at $X_j$ equals $w_j+C$. Distributionally,
$(D^2)'=-2\rho D+2\sum_j(w_j+C)\delta_{X_j}$. Since $\ii qD_q=A(q)/L=0$, taking the $q$ coefficient gives the first identity. Changing the cyclic cut only changes an inessential common offset or translates the Fourier phase with the coordinate origin.

Use $U_a=D*\one_{[-a/2,a/2]}$. At a left edge $\ell_j=X_j-a/2$, its value is $a(w_j+C-1/2)+\rho a^2/2$ by integration just before the jump; the nonoverlap ensures that no other jump enters. Its increase to the right edge is $(1-\rho a)a$. Since $V_a^2=(1-2\rho a)V_a+\rho a(1-\rho a)$, its $q$ coefficient also vanishes. In $(U_a^2)''=2V_a^2+2U_a V_a'$ only the left and right edge terms remain and the common offsets cancel:
\[
 -q^2(U_a^2)_q=\frac{2a}{L}(1-e^{-\ii qa})e^{\ii qa/2}B(q).
\]
This is the decoration identity. Finally expand $(w_i-w_j)^2$. The terms with only one squared weight vanish by $A(q)=0$. The cross term gives $-2|B(q)|^2$.
\end{proof}

Figure~\ref{fig:rank} shows how the rank enters the observable even before a perturbation.
\begin{figure}[htbp]
\centering\includegraphics[width=.97\linewidth]{figures/rank-geometry.pdf}
\caption{From slab centers to rank weights in the undisturbed period-one array. \textbf{A:} The four centers modulo one are $0,1/3,1/2,2/3$; each slab has width $0.06$. \textbf{B:} The mean-zero primitive $D$ descends at slope $-4$ between unit jumps. Open circles mark its one-sided limits; filled dots mark their midpoints $w_j=j-4b_j$, for $j=0,1,2,3$. The repeat at $1$ is not a fifth center. This diagram illustrates the observable, not gap opening.}\label{fig:rank}
\end{figure}

\section{Opening the resonances inside the geometric constraint}\label{sec:witness}
Let $\mathcal X_j$ be the space of coefficients supported in the first $j$ coordinates. On this slice use the angular coefficient $Q_j(c)=(U_{a,c}^2)_{2\pi/L_j}$. The constant in the primitive is immaterial. Choose the same origin for Fourier phases throughout, and cut the cell in a background gap to index the roots without crossings. Then \eqref{eq:move} and the implicit function theorem make all the indexed positions real analytic on the small ball in $\mathcal X_j$. Lemma~\ref{lem:rank} therefore makes $Q_j$ real analytic there.

\begin{lemma}[A witness at each period]\label{lem:witness}
Let $e_j$ be the $j$th coordinate vector. At fixed $j$,
\begin{equation}\label{eq:qexp}
 Q_j(t e_j)=a^2\sinc(\pi a/L_j)\frac{t^2}{4}
 \left(-\frac{4}{3\pi^2}-\frac{4\sqrt3}{27\pi}\right)+O_j(t^3).
\end{equation}
In particular $Q_j\ne0$ on a dense open subset of $\mathcal B\cap \mathcal X_j$.
\end{lemma}
\begin{proof}
Write $H(x)=\cos(2\pi\nu_j x)$ and use the discrepancy $D_t'=\delta_{P_{t e_j}}-4$. Choose its additive constant by holding the discrepancy fixed away from moving jumps. At an unperturbed jump $b_*=m+b_l$, let $s=S'(b_*)$, $u=S''(b_*)$ and $w$ be its midpoint value. In order, $w_l=l-4b_l=(0,-1/3,0,1/3)$, indexing $l=0,1,2,3$. Taylor expansion of $S(b_*+\Delta)+tH(b_*+\Delta)=0$ gives
\[
 \Delta=-tH/s+t^2(HH'/s^2-uH^2/(2s^3))+O_j(t^3)
\]
with all unshifted functions evaluated at $b_*$. Shifting a jump right by $\Delta$ removes from $D^2$ the difference of the two squared affine pieces on the intervening segment. Against a smooth test $f$ its change is
\[
 -\int_0^\Delta 2(w-4y)f(b_*+y)\dd y
 =-2w\Delta f(b_*)+\Delta^2[4f(b_*)-wf'(b_*)]+O(\Delta^3).
\]
The oriented integral covers negative shifts too. Write $C_v=\sum_{m,l}v_l\delta_{m+b_l}$. The linear term is $H C_{2w/s}$, and the quadratic term is $H^2(C_\alpha+C_\zeta')$, where
\[
 \alpha_l=4/s_l^2+w_l S''(b_l)/s_l^3,\qquad \zeta_l=w_l/s_l^2 .
\]
Indeed $C_\zeta'$ differentiates $H^2f$, supplying the term involving $HH'$. The cycle-frequency $-1$ coefficient of this unmodulated distribution is
\[
 A_{-1}=\sum_l(\alpha_l-2\pi\ii\zeta_l)e^{2\pi\ii b_l}
 =-\frac4{3\pi^2}-\frac{4\sqrt3}{27\pi}.
\]
The contributions at $1/L_j$ from order zero and one vanish: the former has integer frequencies, the latter frequencies $m\pm\nu_j$. Among the quadratic shifts only $-1+2\nu_j=1/L_j$ contributes, with cosine-square weight $1/4$. Lemma~\ref{lem:rank} decorates the resulting coefficient to give \eqref{eq:qexp}. The sinc factor is positive. Since $|Q_j|^2$ is real analytic and is not identically zero on this connected ball, its zero set has empty interior. This only requires finding a nearby point on the whole finite slice; it does not assert that perturbing the last coordinate alone works at every background.
\end{proof}

\begin{lemma}[Moving edges]\label{lem:stable}
Let $c_*$ have finite support and let $I$ be a compact interval strictly inside a gap of $H_{\lambda_*,P_{c_*}}$. There are $\epsilon,\eta>0$ such that whenever $\|c-c_*\|_1<\epsilon$, $|\lambda-\lambda_*|<\eta$ and $\operatorname{dist}(E,I)<\eta$, the wave system has an exponential dichotomy. Its constants are uniform over these parameters, all translates and their local $L^1$ hull limits.
\end{lemma}
\begin{proof}
Moving a single slab by $h$ changes it in $L^1$ by at most $2|h|$. Only a uniformly bounded number of slabs meet a unit interval or its $2r$ enlargement. Thus
\[
 \|V_c-V_d\|_{1,\mathrm{unif}}:=
 \sup_x\int_x^{x+1}|V_c(y)-V_d(y)|\dd y \le C_a\|c-d\|_1.
\]
One cannot use sup-norm convergence of the potentials: a displaced jump can have sup-norm error one. The matrix of the wave system on $(y,y')$ has rows $(0,1)$ and $(\lambda V-E,0)$. On each block of fixed length $T$, Duhamel's formula bounds the difference between the transfers for $(c,E,\lambda)$ and $(c_*,E_*,\lambda_*)$ by
\[
 C_T\big(\|c-c_*\|_1+|E-E_*|+|\lambda-\lambda_*|\big)
\]
uniformly in the initial position, for parameters in a bounded neighborhood of $I\times\{\lambda_*\}$. Indeed the integral of the lower-left matrix difference has this bound by the preceding estimate and boundedness of $V$; both propagators are uniformly bounded on such a block.

In a periodic gap the monodromy has reciprocal real eigenvalues, one of modulus greater than one. Its two lines extend by transport to separated periodic line fields. On a compact interval interior to the gap, separation and the expansion per period have uniform positive margins. Over a sufficiently large multiple of the period, narrow cones about the expanding lines map strictly into the next cones and expand by a factor greater than one; the inverse transfers do the same on cones about the contracting lines. Block closeness preserves these strict inclusions and bounds. Intersecting nested cones gives the two invariant lines with exponential estimates, extended across partial blocks by bounded transfers. To pass to a hull limit, take translates converging in local $L^1$. Transfers then converge on each fixed finite block. The phases of the translated periodic reference $c_*$ modulo its period have a convergent subsequence. Its reference cones thus converge at every block boundary on the same subsequence. The closed cone inclusions, chosen with strict margin, and their expansion bounds pass to that subsequence on every block. This yields the same dichotomy constants for each limit, even though local convergence need not itself be uniform on the entire line. All margins can be chosen uniformly for $E_*\in I$ by compactness; take $E_*$ nearest to $E$ in the block estimate. No reference line field for a nonperiodic base is needed. Exponentially decaying solutions on opposite half-lines have uniformly separated directions; their Wronskian Green kernel decays exponentially and supplies a bounded resolvent. This is the usual dichotomy criterion \cite{johnson}.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:main}]
For $n\ge1$ take all finite-support witnesses $c_*$, contrasts $0<\lambda_*<1/n$ and compact, positive-length intervals $I\subset(0,n^{-2})$ strictly inside their periodic gaps, with $\lambda_*/E<1/n$ on $I$. Let $\mathcal O_n$ be the union, over these triples, of the open coefficient balls given by Lemma~\ref{lem:stable}, intersected with $\mathcal B$. This set is open by construction; each member inherits one witness's dichotomy uniformly on $I$ and its whole material hull. To see density, approximate the center of an arbitrary coefficient ball by a finite sequence on $\mathcal X_s$ still in the ball. Choose $j>s$ with $E_0=(\pi/L_j)^2<1/(2n^2)$. Lemma~\ref{lem:witness} gives an arbitrarily close point on $\mathcal X_j$ with nonzero $Q_j$. Proposition~\ref{prop:gap} opens the gap for every sufficiently small positive contrast on \emph{this} slice. Take $\lambda<\min(1/n,E_0/(4n))$ small enough that both edges are between $E_0/2$ and $3E_0/2$. A closed interval of positive length inside the gap gives such a witness, so the original coefficient ball meets $\mathcal O_n$. No estimate uniform in $j$ for the perturbation remainder is needed. The intersection of these open dense sets is dense by Baire's theorem. Take $J_n$ with closure strictly inside a retained interval. Its dichotomy constants, and hence the positive lower bound for the growth rate, hold on its entire closure.

A periodic profile of fixed period $T_0$ cannot lie in this intersection. The constant trial function places the periodic lower edge at or below zero since the potential has mean zero. The first antiperiodic edge tends to $(\pi/T_0)^2>0$ as $\lambda\to0$, by the bounded-perturbation estimate. The first band between these edges contains one common interval of positive energies next to zero for all sufficiently small contrasts, contrary to the gaps.

Write the hull in the topology of local $L^1$ convergence of the slab indicators. The inverse limit of the circles $\R/L_j\Z$ is a compact abelian group with dense real translation orbit. Haar measure is its unique invariant probability under the full real flow. For a compatible sequence of phases $(s_j\bmod L_j)_j$, use the shifted base pattern $S(x+s_1)$ and the factors $\cos(2\pi\nu_j(x+s_j))$. On each finite truncation this is precisely a translate, since all lower periods divide $L_j$. The $\ell^1$ tail bounds are uniform in the phases. The uniformly simple roots therefore give a continuous map to slab profiles in local $L^1$; by compactness its image is exactly the orbit closure. This yields the material hull as an equivariant factor, hence uniquely ergodic. In a retained gap define $g(P,t)$ as the logarithm of the expansion along the unit unstable direction over time $t$. It is additive and continuous on the hull, and bounded for $0\le t\le1$. Write $P_s=P-s$ for a translated hull element. Integrating $g(P_s,1)=g(P,s+1)-g(P,s)$ over $0\le s\le T$ differs from $g(P,T)$ by a bounded quantity, by additivity. Unique ergodicity of the \emph{flow} thus gives uniform convergence of $g(P,T)/T$. Separation from the stable line compares this with $T^{-1}\log\|M_{[0,T]}\|$ up to $O(1/T)$; the dichotomy makes the limit positive.
\end{proof}

For the normalized dielectric equation with $\lambda=-E\,\Delta\varepsilon$, choose $E$ in a retained interval and $\Delta\varepsilon=-\lambda/E$. At the chosen interior energy the witness in Lemma~\ref{lem:stable} supplies an open rectangle in $(E,\lambda)$ throughout which the dichotomy persists. Its intersection with the line of fixed $\Delta\varepsilon$ contains a nonempty open segment. This reparametrizes the small-relative-contrast conclusion: it gives neither a fabrication tolerance nor a lower bound on the gap widths.

\section{What the same coefficient measures in a finite sample}
Terminate a real bounded potential at $0$ and $L$, attach free leads, and suppose $\int_0^L V=0$ and $\int_0^L V(x)e^{2\ii kx}\dd x=0$. For a fixed $k>0$, let $U(x)=\int_0^xV$ and expand the left reflection amplitude $r=\lambda r_1+\lambda^2r_2+\cdots$ at fixed $L$. In the outgoing kernel convention $e^{\ii k|x-y|}/(2\ii k)$ the first term vanishes. Splitting the double integral into its two orderings gives
\[
 r_2=\frac{2}{(2\ii k)^2}\int_0^L e^{2\ii kx}V(x)U(x)\dd x
     =\frac{\ii}{2k}\int_0^L e^{2\ii kx}U(x)^2\dd x ,
\]
by integration by parts since $U(0)=U(L)=0$. At a reciprocal $2k$, flux conservation $T=1-|r|^2$ yields the exact finite Taylor coefficient
\begin{equation}\label{eq:born}
 [\lambda^4]\frac{-\log T}{2L}=\frac{L |(U^2)_{2k}|^2}{8k^2}.
\end{equation}
The analogous second-order effective potential in oscillatory media has precedents \cite{dvw}. The equality here holds without a closure approximation. It does \emph{not} exchange the limits $L\to\infty$ and $\lambda\to0$.

There is a stationary replacement for a primitive pinned at a finite endpoint. For a bounded, mean-zero stationary field $V$ with an open hole about zero in its spectral measure, take a smooth Fourier cutoff $\chi$ supported inside the hole and equal to one near zero. Let $g=\mathcal F^{-1}\chi$ and $h(x)=\one_{(0,\infty)}(x)-\int_{-\infty}^xg$. Then $h\in L^1$, $h'=\delta-g$ and $U=h*V$ is bounded and stationary; $U'=V$ as $g*V$ vanishes in mean square. For mean-zero $U$, the covariance of $U^2$ equals twice the square of the covariance of $U$, plus the fourth joint cumulant at $(0,0,x,x)$. When the spectral densities and transforms exist, the Gaussian part in the convention $S_V(p)=\int_{\R}\E[V(x)V(0)]e^{-\ii px}\dd x$ is
\[
 \frac{1}{\pi}\int_\R\frac{S_V(p)S_V(q-p)}{p^2(q-p)^2}\dd p .
\]
Dropping the cumulant is not justified by the ordinary spectral hole. Even a continuous spectral density for $U^2$ is not automatic. A formula replacing the right side of \eqref{eq:born} by a limiting spectral density for a quenched Lyapunov exponent would require additional arguments.

\section{Hidden fluctuations in a stationary material}\label{sec:random}
The witness of Lemma~\ref{lem:witness} is periodic. Hidden power can also be exhibited in a stationary, nonperiodic ensemble without treating a finite optimized cell as a random sample from an unknown limit. Use the zero-set construction of Bj\"orklund \cite[\S5]{bj} with $F=S+tH$,
\[
 H(x)=\sum_{n\in\Z}\epsilon_n\psi(x-n),\qquad
 \widehat\psi=\theta\in C_c^\infty((-\tau,\tau)),\quad
 \tfrac12<\tau<1,\qquad \sum_{m\in\Z}\theta(\xi+m)=1 .
\]
Here $\epsilon_n$ are independent fair signs and $\theta$ is real and even. Uniform Schwartz summability bounds $H$ and its derivatives. Independently choose a uniform phase in $[0,1)$ and translate the entire layout by it. This is the stationary suspension of the Bernoulli shift. For sufficiently small $0<|t|$ this construction has the exact ordinary hole and is nonperiodic almost surely. For the latter conclusion, orbit recovery in \cite[Prop.~5.7]{bj} uses the two marker harmonics of $S$ to force a period to be an integer. Here $\psi(n)=\one_{\{n=0\}}$ at integer $n$ by the periodization of $\theta$. Hence $H(n)=\epsilon_n$, so an integer period would force a periodic sign sequence, an event of probability zero. At $t=0$ the layout is periodic. Independent signs in the generating field do not imply independent single-slab transfer matrices.

Normalize the bounded discrepancy $D_t$ by continuing the same indexed affine pieces of slope $-4$ between jumps as in the witness proof, then translate it along with the layout. A constant shift of the primitive does not affect the frequencies of $D_t^2$ in the ordinary hole away from zero, since $D_t$ itself has no such frequencies. The first variation from Lemma~\ref{lem:witness} is $C_{2w/s}H$. The period-one comb here is
\[
 C_{2w/s}=\frac2{9\pi}\sum_{n\in\Z}(\delta_{n+1/3}-\delta_{n+2/3}).
\]
Its mean coefficient is zero and its first harmonic is $c_1=-2\ii\sqrt3/(9\pi)$. Pick a complex Schwartz filter $f$ with nonzero smooth Fourier transform supported on a compact interval in $(1-\tau,1)$ where $\theta(\xi-1)$ does not vanish: on $(\tau,1)$ it equals one by periodization and the support of $\theta$. The periodic zeroth-order squared discrepancy does not enter this band. The Fourier transform of $\sum_n\epsilon_n\delta_n$ is $1$-periodic, in the distributional sense. Consequently filtering $C_{2w/s}H$ there multiplies this transform by $c_1\widehat f(\xi)\theta(\xi-1)$: among the shifted copies $m=0,1$ the former has zero coefficient. Conditional on the phase, independence gives the sum of squared filter weights. Averaging the phase converts that sum into the squared $L^2(\R)$ norm of their interpolation kernel. Plancherel yields
\begin{equation}\label{eq:variance}
 \E\big|[f*(D_t^2-\E D_t^2)](0)\big|^2
 =t^2\frac4{27\pi^2}\int|\widehat f(\xi)|^2|\theta(\xi-1)|^2\dd\xi+O_f(|t|^3).
\end{equation}
For the remainder, the jump shifts are $-tH/s+O(t^2)$ uniformly in $n,l$ and the signs. The error for a single jump tested against a translated $f$ is bounded by $C t^2$ times the supremum of $|f|+|f'|$ in a fixed neighborhood of that jump. These suprema have a uniformly bounded sum over all jumps and origin phases. After filtering the $L^2$ error is thus $O(t^2)$, giving the stated cross-term bound. For each fixed nonzero filter with the stated support, the integral is positive; the permissible bound on $|t|$ may depend on that filter. The variance is then positive for every sufficiently small nonzero $t$. This is a statement about spectral measure on the tested band, not a pointwise density, transport exponent or mobility edge. It also applies after slab decoration: on that band the differentiated edge identity in Lemma~\ref{lem:rank} gives the multiplier $a^2\sinc(\pi a\xi)$. Indeed the terms supported by the ordinary comb or its primitive vanish on the band, and the two translated rank-weighted combs give the same sine factor as in the periodic proof. Thus the variance formula for the decorated primitive uses the same integral with $\widehat f$ replaced by $a^2\sinc(\pi a\xi)\widehat f$.

For an irrational single frequency $1/2<\nu<1$, the same jump expansion has a linear harmonic at $1-\nu$ and a quadratic coefficient $t^2 A_{-1}/4+O_\nu(t^3)$ at $2\nu-1$. The coefficients are the torus averages for the two incommensurate frequencies; the uniform remainder estimate after integrating moving jumps bounds every fixed Fourier coefficient. In this variant one can send the latter frequency to zero by varying $\nu$, which changes the material. A rational check with $\nu=27/47$ (188 centers), $t=0.00375$, gives relative errors $1.79\times10^{-5}$ and $3.51\times10^{-5}$ against the linear and quadratic leading terms, respectively. The constrained theorem differs by holding the final material fixed.

Figure~\ref{fig:harmonics} compares all four sampled displacements in this rational control.
\begin{figure}[htbp]
\centering\includegraphics[width=.97\linewidth]{figures/hidden-harmonics.pdf}
\caption{Hidden harmonics at $\nu=27/47$ in a period-47 cell. \textbf{A:} Circles and squares are the computed magnitudes of the Fourier coefficients of $D_t^2$, at $\xi=20/47$ and $7/47$ cycles per unit length, respectively. Dashed lines give the linear and quadratic leading terms, not fits. \textbf{B:} The relative errors $|z-z_{\rm lead}|/|z_{\rm lead}|$ use the complex coefficients before taking magnitudes; connecting lines only guide the eye. These are finite-cell checks, not wave-gap or localization measurements.}\label{fig:harmonics}
\end{figure}

\section{Cancellations and finite precision checks}\label{sec:controls}
\paragraph{An enclosure for seven doubly dark modes.}
Take $N=L=32$, so $\rho=1$, and set $q_m=2\pi m/32$. Impose $A(q_m)=B(q_m)=0$ for $1\le m\le7$. Their real and imaginary parts, divided by 32, define 28 real equations $F(x)=0$. At fixed coordinates numbered $0,2,4,30$ the other 28 coordinates are variables. A finite-decimal approximate solution $x_0$ and a finite-decimal inverse-Jacobian approximation $Y$ give the map $G(x)=x-YF(x)$. Re-evaluation of the decimal data by interval arithmetic on the closed sup-norm box of radius $10^{-20}$ gives
\[
 \|YF(x_0)\|_\infty<9.234\times10^{-62},\qquad
 \sup_{\rm box}\|I-YDF(x)\|_\infty<2.730\times10^{-17}.
\]
The image radius is below $2.730\times10^{-37}$, strictly inside the box. The map is a contraction; $YDF(x_0)$ is invertible by the second bound, hence $Y$ is invertible, so the fixed point solves the actual equations. The center's smallest spacing exceeds $0.3940$, with errors at most $2\times10^{-20}$ in each spacing. Widths $0.01$, $0.1$ and $0.2$ therefore remain nonoverlapping. This is a computer-assisted enclosure conditional on the outward rounding of the interval implementation, not proof-assistant verification. Lemma~\ref{lem:rank} then gives simultaneous ordinary and hidden cancellations at the seven harmonics for each such width.

At the enclosure \emph{center} with $a=0.1$ and $k=3\pi/32$, cut the cell at the first slab's left edge and multiply the constant-segment transfers in spatial order. The coefficient of $\lambda^3$ in the free-lead reflection amplitude, evaluated at 80 digits, is $r_3\simeq-0.02175737+0.00144860\ii$. This is not an interval bound for the nearby exact solution. A period-one slab control at the same wave number gives $r_3\simeq-0.00565599+0.00044634\ii$ and has a Bloch pass band. A nonzero finite third coefficient is not proof of localization. Nor does exact double cancellation in a supercell imply a transparent infinite disordered material.

\paragraph{Ordinary-only controls.}
For density-one periodic cells of length $L=N$, use $M=\lfloor0.30(N-1)\rfloor$, $K=2\pi M/N$ and width $a=\phi=0.01$. Starting from seeded uniform centers, minimize the first $M$ collective Fourier powers with a quadratic spacing penalty below $0.03$ (L-BFGS-B), then correct the Fourier residuals by least squares. Reject overlapping slabs. For these accepted cells, the band-averaged normalized statistic $L|(U_a^2)_q|^2/\phi^4$ ($\phi=\rho a$) remains appreciable in a sampled interior band ($0.35\le q/K\le0.65$). For $N=64,128,256,512,1024$ the sample means were respectively $0.00830,0.00959,0.00891,0.00846,0.00811$ from $6,6,6,4,4$ samples. These finite optimizer outcomes show why the rank statistic is worth checking. Neither convergence of the sampling laws nor a nonzero thermodynamic limit follows. Cases without enforced nonoverlap are excluded.

\paragraph{A separate obstruction to using only pointwise powers.}
On the $2\pi$-periodic cell write $z=e^{\ii x}$ and take $F(z)=z^M\prod_s(z-a_s)/(1-\overline{a_s}z)$ with $|a_s|<1$ and put $U=\Re F$, $V=U'$. Since $|F|=1$, each power of $U$ is a linear combination of a constant, powers of $F$, and their conjugates. Every nonconstant frequency has modulus at least $M$; for $U^2$ the cutoff is $2M$. But a wave resolvent contains intermediate momenta rather than just pointwise powers. For $M=8$, $a_1=0.45e^{0.3\ii}$, $a_2=0.6e^{1.7\ii}$, and transfer from $k=3/2$ to $-k$, set $d_j=k^2-(k+j)^2$, $S_R=\{-R,\ldots,R\}\setminus\{0,-3\}$. With $V_j$ the normalized Fourier coefficients of $V$, the third bare-energy off-diagonal term is
\[
 \sum_{j,l\in S_R}\frac{V_{-3-j}V_{j-l}V_l}{d_j d_l}
 \simeq (-2.75451-3.12572\ii)\times10^{-6}.
\]
The coefficients come from a uniform 32,768-point transform; $R=80,120,160$ agree to the digits shown. This is a numerical check in a smooth \emph{periodic} control, not a binary-slab or infinite disordered example.

\paragraph{Band edges, not just a scattering coefficient.}
For periodic witnesses in \eqref{eq:model} we also compute the actual discriminant. In each constant segment of length $d$ with $p^2=E-\lambda V$, use the transfer
\[
 \begin{pmatrix}\cos(pd)&\sin(pd)/p\\-p\sin(pd)&\cos(pd)\end{pmatrix}
\]
with its continuous extension at $p=0$. Multiply the segment matrices in traversal order and solve $\operatorname{tr} M(E)=-2$ on either side of the local discriminant minimum. Table~\ref{tab:gap} uses 65 decimal digits, geometric amplitude $t=0.08$ and width $a=0.06$. At the central energy inside each gap $\operatorname{tr}M<-2$, giving $\gamma=L^{-1}\operatorname{arcosh}(|\operatorname{tr}M|/2)$. The predicted splitting supplies an initial guess; the table reports independently solved edges.
\begin{table}[ht]
\centering
\caption{Periodic energy widths and midgap growth rates. The ratio divides the solved width by $2\lambda^2|Q_j|$.}\label{tab:gap}
\begin{tabular}{rrrrr}\toprule
$L$ & $\lambda$ & solved width & ratio & midgap $\gamma$\\\midrule
9&0.04&$4.05966\times10^{-9}$&0.999742&$2.90752\times10^{-9}$\\
9&0.02&$1.01505\times10^{-9}$&0.999871&$7.26974\times10^{-10}$\\
9&0.01&$2.53778\times10^{-10}$&0.999935&$1.81755\times10^{-10}$\\
27&0.02&$1.01511\times10^{-9}$&0.999867&$2.18105\times10^{-9}$\\
27&0.01&$2.53794\times10^{-10}$&0.999933&$5.45300\times10^{-10}$\\\bottomrule
\end{tabular}
\end{table}
For $L=9$, reducing $t$ from $0.08$ to $0.04$ and then $0.02$ gives ratios of $\Re Q_j$ to its signed quadratic prediction $1.01638$, $1.00402$, $1.00100$. The relevant free energies at the two periods are about $0.121847$ and $0.013539$. The gap is narrow enough that sampling only at the unshifted free energy would miss it. These are high-precision numerical checks, not interval enclosures; no infinite-period limit is taken from the table.

Figure~\ref{fig:gaps} locates two of the solved intervals relative to the free crossing.
\begin{figure}[htbp]
\centering\includegraphics[width=.97\linewidth]{figures/displaced-gaps.pdf}
\caption{Displacement versus splitting for two separate periodic cells ($t=0.08$, $a=0.06$, $\lambda=0.02$). Each row subtracts its own free energy $E_0=(\pi/L)^2$. \textbf{A:} The dashed line is the free crossing. \textbf{B:} Enlargement of the shaded window. Colored segments terminate at the two independently computed antiperiodic band edges. On this scale the displacement from $E_0$ is much larger than the gap width in either cell.}\label{fig:gaps}
\end{figure}

\section{What remains open}
Theorem~\ref{th:main} disproves a universal implication from ordinary geometric stealth to a contrast-uniform transparent low-energy interval. It does not prove the converse rigidity proposal: that an ergodic material of nonoverlapping equal slabs with such a transparent interval at \emph{every} sufficiently small contrast must be periodic. One would have to convert information about the physical transfer system into information about patterns. A common low-frequency gap for a dense family of \emph{centered pattern observables} is a much stronger premise than a gap for the material alone: by continuity of spectral projections it passes to their closed linear span in the Koopman space. For ergodic uniformly discrete simple point processes of positive intensity, Bj\"orklund proves periodicity under a common gap at all pattern orders \cite[Prop.~8.1, v1]{higher}. In one dimension even first-order stealth suffices under finite local complexity \cite[Prop.~8.5, v1]{higher}. A bounded interval of allowed spacings is not a finite list of allowed patches. Continuum spectral rigidity results with finite-decomposition hypotheses likewise cannot be applied on the strength of bounded spacings alone \cite{kls}. Neither condition follows here from a vanishing wave exponent. The squared primitive isolates one physical obstruction that \emph{can} be computed directly from the layout and made to act at arbitrarily low energies. It is not the full wave hierarchy.

\paragraph{Contributions and verification.} Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed the research and validation methods, and oversaw the work. Astra 6.2 assisted with mathematical derivations, literature analysis and manuscript preparation. Gemini Neon provided an independent critique. No human proof verification or formalization is claimed.

\end{document}